\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,fancyhdr,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{19,68,93}
\usepackage[pdfencoding=auto,colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Reflection positivity and joint insertions for Wilson fermions with unequal masses},pdfauthor={Luka Buttigan}}
\newcommand{\dd}{\,\mathrm{d}}

\newcommand{\Tr}{\operatorname{tr}}

\newcommand{\CC}{\mathbb C}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\qsrc}[2]{\href{https://github.com/yang-mills-group/OpenAI-QCD-20261104/blob/53f81cafe5cb9cd18cd0d5b49b8364cce50a0fe7/proof/YM/#1.lean}{#2}}
\newcommand{\reviewlink}[2]{\href{https://github.com/yang-mills-group/QCD/blob/9b2971888b9d525431bdb398ae2cb3ac33bf28e5/#1}{#2}}
\newcommand{\sourcevolume}{\href{https://github.com/yang-mills-group/OpenAI-informal-20261115}{\emph{Continuum Yang--Mills theory}}}
\newcommand{\licensecredit}{\par\smallskip\noindent\small
Copyright 2026 Luka Buttigan. Distributed under the
\href{https://creativecommons.org/licenses/by-nc-nd/4.0/}{Creative Commons Attribution-NonCommercial-NoDerivatives 4.0 International License (CC BY-NC-ND 4.0)}.\par}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Ber}{\operatorname{Ber}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Ker}{\operatorname{ker}}

\newcommand{\Id}{\mathbf{1}}
\newcommand{\Lam}{\Lambda}

\newcommand{\G}{\mathrm{SU}(3)}

\newcommand{\cB}{\mathcal B}

\begin{document}
\thispagestyle{plain}
\begin{flushleft}
{\sffamily\bfseries\fontsize{20}{23}\selectfont Reflection positivity and joint insertions\\[2pt] for Wilson fermions with unequal masses\par}
\medskip
{\large Luka Buttigan}\hfill 20 December 2026\par
\small Independent researcher\quad
\href{mailto:luka.buttigan@outlook.com}{luka.buttigan@outlook.com}
\end{flushleft}

\noindent\textbf{Abstract.}
A finite-lattice question in the review of the six-flavor QCD
construction is whether reflection positivity survives unequal masses
and odd insertions with the stated antiperiodic seams. We give an
independent proof. At the two cuts opposite spin projections occur.
Keeping their signs gives an explicit sum of positive forms, including
for baryon insertions. We then verify the exact blocking identity
coefficient by coefficient for graded sources. For every strict
reduction of the number of sites we construct gauge-invariant odd
insertions for which one blocked numerator is zero but the joint
measurement is strictly positive. Thus even complete knowledge of the
two separate blocked numerators can lose the mixed coefficient.
We also give a lower bound on the partition function which stays
positive at zero on-site coefficient, and a converse test of the
plaquette weight with gauge-invariant insertions. All statements are
at finite volume.

\section{Two checks at finite cutoff}\label{sec:intro}

A quark and an antiquark contribute a determinant after the fermions
are integrated out. Six identical real determinants give a nonnegative
product. For six different masses that argument is unavailable.
There is a second problem. A block transformation can send a single
odd insertion to zero while retaining its product with a second
odd insertion. This matters when measuring baryons, which contain
three quark fields.

The Part VI audit of the Yang--Mills group \cite{audit}, page 3,
asks for two checks in the conventions of Ref.~\cite{informal}.
The first is an independent Grassmann proof of the link-plane
inequality of Lemma~97.1. The second is a coefficient calculation
for Eq.~(97.8) with an odd source and two joint sources. Sections
\ref{sec:rp} and \ref{sec:block} give those checks. The first
concerns an inequality for the original measure. The second transports
a number computed from that measure. It is important to keep the
two statements separate.

Reflection positivity for lattice gauge fields with fermions goes
back to Osterwalder and Seiler \cite{os}. Related transfer and
graded positivity constructions appear in Refs.~\cite{luscher,jaffe}.
The finite claims already occur in the informal construction.
The archived Lean development \cite{archive} also contains the
unequal-mass theorem
\qsrc{Massive/Finite/Squares}{\code{Regulator.raw\_reflection}}
and the exact transfer statements
\qsrc{Massive/RG/Exact}{\code{Transfer.conserves}} and
\qsrc{Massive/RG/History}{\code{Scheme.conservation}}.
The audit concerned the written argument, and recorded that it
had not examined this Lean code.

We go further in three ways. Section~\ref{sec:loss} shows exactly
how the mixed measurement can survive a loss of information.
Section~\ref{sec:lower} bounds the partition function by retaining
a whole direction of fermion propagation. Section~\ref{sec:converse}
asks which signs the inequality would force if the weight or the
seams were changed. None of these finite results evaluates a
multiscale remainder in the continuum construction.

\section{The reflection inequality}\label{sec:rp}

\subsection{Conventions and statement}

Let $\Lam=(\mathbb Z/n\mathbb Z)^4$ with $n=2l\ge4$.
An oriented positive link carries $U_{x,a}\in\G$. A reversed link
carries its inverse. Each positive link has probability Haar
measure. We write $U_p$ for the ordered product around an elementary
plaquette. There is one common gauge field for all $N_f$ flavors.
Take the Wilson weight \cite{wilson}
\begin{equation}
 w_\beta(U)=\exp\!\left[\frac{\beta}{3}
                 (\operatorname{Re}\Tr U-3)\right],\qquad \beta\ge0 .
 \label{eq:wilson}
\end{equation}
Multiplication of this weight by a positive constant changes the
unnormalized expressions by the same overall factor.

The positive covariant shift $T_a\psi(x)=s_{x,a}U_{x,a}\psi(x+e_a)$
has one negative seam on each circle. The gauge field is periodic.
Take Hermitian Euclidean Dirac matrices with
$\{\gamma_a,\gamma_b\}=2\delta_{ab}$, $P_a^\pm=(1\pm\gamma_a)/2$.
For flavor $f$ put
\begin{equation}
 D_f=d_f\Id-\sum_{a=1}^4 h_{fa}
                 (P_a^- T_a+P_a^+ T_a^\dagger),\qquad
 d_f=4+m_f .
 \label{eq:dirac}
\end{equation}
The Wilson problem uses $N_f=6$ and $h_{fa}=1$. We allow
independent real $d_f$ and nonnegative directional coefficients
$h_{fa}$, constant over the lattice. These extra choices let us
turn off some links in a comparison later.

Let $d(n)=12N_f n^4$. At each site order the flavors, then the
four spin indices, then the three colors. Order sites
lexicographically within each half, with the negative half first.
The generators at each index $i$ occur in the order
$\psi_i,\bar\psi_i$, independent Grassmann variables. Define
$\Ber_n$ as extraction of the coefficient of
$\vol_n=\prod_i\psi_i\bar\psi_i$. Reordering entire pairs costs no
sign. In this convention
$\Ber_n\exp(-\bar\psi D\psi)=\det D$. To see this, expand the
exponential through its top degree. Each bar must occur once.
Putting all matching columns into their paired slots gives the
sign of their permutation. The signs in moving each diagonal
column before its bar cancel the signs in the exponent.
Define
\begin{align}
 f_n&=\prod_p w_\beta(U_p)\exp\!\left(-\sum_f\bar\psi_fD_f\psi_f\right),
 \nonumber\\
 J_n(A)&=\int \Ber_n(A)\dd U,\qquad
 \mathcal L(X)=J_n(f_n X),\qquad Z=\mathcal L(1).
 \label{eq:measure}
\end{align}
Bounded Borel coefficients suffice. Distinguish the Grassmann
density $f_n$, its scalar part, its paired top coefficient at fixed
links and the final number $Z$.

Choose direction $t$ normal to the cut. In this coordinate put the
positive half at $0,\ldots,l-1$. The reflection $\theta$ sends
$j$ to $-1-j$. Move the normal seam to the bond from $l-1$ to $l$.
Indeed, two sign patterns of equal product differ by
$s'_{j}/s_j=\epsilon_j\epsilon_{j+1}$ with periodic
$\epsilon_j=\pm1$, obtained successively around the circle.
Multiply both spin variables on each slice by $\epsilon_j$.
This has unit Berezin factor. Apply this same substitution to
every insertion, including its translated paths.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(344,62)
\small
\put(172,56){\makebox(0,0){Positive half}}
\put(28,27){\line(1,0){111}}
\put(205,27){\line(1,0){111}}
\put(172,27){\makebox(0,0){$\cdots$}}
\put(28,27){\circle{5}}\put(316,27){\circle{5}}
\put(102,27){\circle*{5}}\put(242,27){\circle*{5}}
\put(65,13){\line(0,1){27}}\put(279,13){\line(0,1){27}}
\put(28,11){\makebox(0,0){$-1$}}
\put(102,11){\makebox(0,0){$0$}}
\put(242,11){\makebox(0,0){$l-1$}}
\put(316,11){\makebox(0,0){$l$}}
\put(65,48){\makebox(0,0){Near cut $(+)$}}
\put(279,48){\makebox(0,0){Far cut $(-)$}}
\end{picture}
\par\small The two end bonds of the positive half carry opposite seam signs.
\end{center}

Write $\Theta$ for antilinear reflection with reversal of the
order of Grassmann letters. Reflect a link with its orientation,
taking the inverse if the stored orientation is reversed. Complex
conjugate the coefficients after reflecting the links. In spin
indices put
\begin{equation}
 \Theta\psi_{x,s}=-\sum_r\bar\psi_{\theta x,r}(\gamma_t)_{rs},
 \qquad
 \Theta\bar\psi_{x,s}=-\sum_r(\gamma_t)_{sr}\psi_{\theta x,r}.
 \label{eq:theta}
\end{equation}
Color and flavor indices are unchanged. Hermiticity and
$\gamma_t^2=1$ give $\Theta^2=1$.

\begin{theorem}[Two cuts]\label{th:rp}
For gauge-invariant $X$ on the positive half,
\begin{equation}
                  \mathcal L(\Theta X\, X)\ge0 .
 \label{eq:rp}
\end{equation}
The support includes each spin variable and both ends of each
link in $X$. All must lie in the half, with no crossing link.
The assertion allows either parity and their sums. It remains
true if \eqref{eq:wilson} is replaced by any real continuous
central inversion-even function $w$ for which the convolution
kernel $w(VW^\dagger)$ is positive semidefinite.
\end{theorem}

For a path insertion the support condition is checked on every
step of the path, including any connector. For instance a straight
normal segment based at $j$ of length $b\ge0$ in the positive
direction is admitted when $0\le j\le j+b<l$. Endpoints alone
cannot certify a winding path. Reflection maps each allowed edge
to an internal edge in the other half. After a translation we
recheck the support of the translated stencil and all seam signs.

\subsection{The two half integrals}

\begin{proof}[Proof of Theorem~\ref{th:rp}]
Choose a unitary spin basis diagonalizing $\gamma_t$.
The change on columns and its inverse on bars have cancelling
determinants. For an eigenvalue $\sigma=\pm1$, reflection maps
$\psi\bar\psi$ to $(-\sigma\psi')(-\sigma\bar\psi')=\psi'\bar\psi'$.
Reversal of the order of the pairs gives no further sign. Thus
reflection maps the paired top in one half to the paired top in
the other. Lower degrees remain lower. On reflected internal
link configurations,
\begin{equation}
         \Ber_-(\Theta A)=\overline{\Ber_+(A)} .
 \label{eq:conj}
\end{equation}
The column and inverse bar color actions are exchanged by the
conjugation in \eqref{eq:theta}. In particular $\Theta X$ is
gauge invariant whenever $X$ is.

\paragraph{Crossing links.}
The two planes contain disjoint crossing bonds since $l\ge2$.
Fix their link values. For each such bond $x\to y$ use endpoint
transformations with $g_x U_{xy}g_y^{-1}=1$, setting one endpoint
to the identity. No site is used twice. This is a fixed change
of variables on the remaining links, with invariant Haar measure.
Make the corresponding change on spinors and bars. The Berezin
factor is one and both insertions are unchanged as functions of
the transformed variables. The integral with the crossing links
fixed thus equals its value when they are all identity. Integrating
their old values multiplies by one. No infinite volume or
gauge-group volume enters this step.

Let $F_+$ be the product of all positive-half internal factors,
including mass terms. Its counterpart is $\Theta F_+$.
For a hop with matrix $M$ the reflected reversed spin matrix is
$\gamma_t M^\dagger\gamma_t$. It interchanges $P_a^\pm$ for
$a\ne t$, and fixes $P_t^\pm$. For tangential hops the reflected
reversal changes a forward to a backward hop. For a normal hop
the geometric reflection already reverses the direction. Each
real $d_f$ is reflected to itself. Internal seam signs agree.

\paragraph{Where the far sign is used.}
Write $p$ for the endpoint on the positive side and $q=\theta p$
for its partner. In the following table the subscripts on the
letters are the eigenvalues of $\gamma_t$. Each row occurs once
for every spin in that eigenspace and for every color and flavor.
We omit the common factor $h_{ft}$.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Plane & Positive letter $\xi$ & $\Theta\xi$ & $\Theta\xi\,\xi$
in hopping order\\
\midrule
Near & $\psi_{p,-}$ & $\bar\psi_{q,-}$ & $\bar\psi_{q,-}\psi_{p,-}$\\
Near & $\bar\psi_{p,+}$ & $-\psi_{q,+}$ & $\bar\psi_{p,+}\psi_{q,+}$\\
Far & $\psi_{p,+}$ & $-\bar\psi_{q,+}$ & $-\bar\psi_{q,+}\psi_{p,+}$\\
Far & $\bar\psi_{p,-}$ & $\psi_{q,-}$ & $-\bar\psi_{p,-}\psi_{q,-}$\\
\bottomrule
\end{tabular}
\end{center}
At the far plane the negative signs are exactly those of the
antiperiodic seam. For each crossing letter $\alpha$ write
$c_\alpha=h_{ft}$. The crossing exponential is
\begin{equation}
          \prod_\alpha (1+c_\alpha\Theta\xi_\alpha\,\xi_\alpha).
 \label{eq:cross}
\end{equation}
Each quadratic squares to zero and commutes with the others.
Order these letters by plane, then by the original positive
generator order. For an increasing subset $I$ put
$\xi_I=\prod_{\alpha\in I}\xi_\alpha$ and
$c_I=\prod_{\alpha\in I}c_\alpha$. Direct multiplication gives
\begin{equation}
 \left(\prod_{\alpha\in I}\Theta\xi_\alpha\,\xi_\alpha\right)
                    \Theta X\,X
          =\Theta(\xi_I X)\,\xi_I X .
 \label{eq:odd}
\end{equation}
For one letter, commute its even square past $\Theta X$.
Iteration puts the reflected letters in reverse order. Thus
\eqref{eq:odd} works also when $X$ is odd.

\paragraph{Remaining gauge integral.}
Let $V$ and $W$ be the two lists of tangential links just inside
the cuts, with the negative list identified by reflection. Each
list has $E=6n^3$ entries. Each crossing plaquette now contributes
$w(V_e W_e^\dagger)$, up to cyclic permutation or inversion.
Put
\[
  K(V,W)=\prod_{e=1}^E w(V_e W_e^\dagger),\qquad
  b_I(V;X)=\int\Ber_+(F_+\xi_I X)\dd U_{\rm int,+},
\]
integrating the other positive interior links. The negative
integral is the conjugate by \eqref{eq:conj}. Each half top has
even degree. Taking both top coefficients in the stated order
therefore gives
\begin{equation}
 \mathcal L(\Theta X\,X)=\sum_I c_I
   \int \overline{b_I(W;X)}\,K(V,W)\,b_I(V;X)\dd W\dd V .
 \label{eq:gram}
\end{equation}
Opposite parities of $X$ cannot contribute to the same $b_I$.
For \eqref{eq:wilson}, $\operatorname{Re}\Tr(VW^\dagger)$ is a
real Gram kernel on the real and imaginary parts of matrix entries.
Exponentiating with nonnegative coefficient preserves positivity
by the power series and tensor products. The same product argument
applies to any weight in the theorem. Every summand of
\eqref{eq:gram} is nonnegative.
\end{proof}

The general link-plane principle of Ref.~\cite{os} enters here
through conjugate halves coupled by a positive kernel. The formula
above specifies both planes of the finite torus, the orientation
of the paired integrations and the seam on odd fields. These
choices also fix the sign of a product of two baryon insertions.
Taking $X=1$ proves $Z\ge0$. Strict positivity for every real
Wilson diagonal will follow in Sec.~\ref{sec:lower}. This argument
does not assign a sign to the unequal-mass determinant product
at fixed links.

\paragraph{The equal-mass clause of Lemma 97.1.}
With six equal masses and Wilson hopping, even an arbitrary real
$\beta$ gives a nonnegative gauge marginal. Indeed the chirality
matrix $\gamma_5$ anticommutes with every $\gamma_a$ and is a
Hermitian involution, so $\gamma_5D_f\gamma_5=D_f^\dagger$.
Each determinant is real and the product is its sixth power.
At identity links the squared singular value at momentum $p$ is
\[
  \left(m+\sum_a(1-\cos p_a)\right)^2+\sum_a\sin^2p_a,
       \qquad p_a=(2j_a+1)\pi/n .
\]
This is positive for every real common $m$ when $n$ is even,
including $n=2$. An open set of links then gives strictly
positive weight. This argument with $\beta$ of either sign is
specific to the normalization. Gauge changes and common unitary
flavor changes cancel between columns and bars. Translations use
the simultaneous seam substitution above, and signed permutations
of the axes use a unitary Clifford lift and its inverse on the
bars. These substitutions give the symmetries with the stated
continuation across seams.

\section{An exact identity with the sources left in}\label{sec:block}

Use a fine side $n$ and a coarse side $c$. Let $Q(U)$ map the
fine columns to the coarse columns, with the adjoint acting on
bars. In Sec.~97.4 of Ref.~\cite{informal} this is the common
spin-independent site and color average with parallel transport
and signed paths. Its scale is included in $Q$. Write $k(U,V)$
for the whole gauge blocking density, with any shared choices
made jointly. What we need below is
$\int k(U,V)\dd V=1$ for every $U$. Let $\zeta,\bar\zeta$ be
the new generators and put
\begin{align}
 K_U&=\exp[-(\bar\zeta-\bar\psi Q^\dagger)(\zeta-Q\psi)],\\
 (\cB A)(V)&=R_s\int k(U,V)\Ber_n\big(A(U)K_U\big)\dd U .
 \label{eq:block}
\end{align}
Here $R_s$ multiplies each coarse letter by $s>0$. It leaves all
external letters alone. In particular it need not multiply a
density by a single scalar before the final integration.

\begin{theorem}[Coefficient identity]\label{th:coeff}
Let the density take values in the graded tensor product of the
fine Grassmann algebra and a finite-dimensional graded source
algebra. For bounded coefficients and kernels as above,
\begin{equation}
                    J_c(\cB A)=s^{2d(c)}J_n(A)
 \label{eq:identity}
\end{equation}
as an equality in the source algebra. The same holds for
integrable coefficients whenever the displayed integrals are
absolutely convergent coefficient by coefficient.
\end{theorem}
\begin{proof}
Order all fine pairs first, then all coarse pairs, then a fixed
homogeneous basis for the external algebra. The kernel is even.
In the $i$th coarse pair its factor is
\[
  1+(\zeta_i-(Q\psi)_i)
            (\bar\zeta_i-(\bar\psi Q^\dagger)_i).
\]
The two shifted odd factors anticommute and square to zero.
Only one term in the product of these factors contains every
coarse letter. It is the paired coarse top with coefficient one.
There is no determinant involving $Q$. Thus $\Ber_c K_U=1$.
Extracting either top crosses an even number of letters, so the
partial integrations commute. Also $\Ber_c R_s=s^{2d(c)}\Ber_c$.
For any external basis coefficient, Fubini gives
\[
 \Ber_c\Ber_n(AK_U)=\Ber_n A,\qquad
 J_c(\cB A)=s^{2d(c)}\int\Ber_n A(U)
                   \left(\int k(U,V)\dd V\right)\dd U .
\]
This proves \eqref{eq:identity}. No inverse fermion matrix was used.
\end{proof}

\paragraph{One odd insertion.}
If $X$ is odd, $\cB(f_n X)$ remains odd, because multiplication
by the kernel and extraction of a paired top preserve parity.
Its final integral is zero at every stop. Its coefficients before
the final integral need not be zero. For example, with one fine
pair, one coarse pair and $Q=1$,
$\Ber_{\rm fine}[\psi K]=\zeta$, which rescales to $s\zeta$.

\paragraph{Two joint insertions.}
Take odd $X,Y$ and two external odd generators $\eta,\nu$.
The order here fixes the sign. Moving $\eta$ past $Y$ gives
\begin{equation}
        (1+X\eta)(1+Y\nu)
        = 1+X\eta+Y\nu-XY\eta\nu .
 \label{eq:joint}
\end{equation}
The coefficient of $\eta\nu$ in the integrated blocked density
is $-s^{2d(c)}J_n(f_nXY)$. To test a nonzero coefficient at
the actual Wilson regulator, fix a single index $i$ and use
\[
       X=\psi_i,\qquad
       Y=\bar\psi_i\prod_{j\ne i}\psi_j\bar\psi_j .
\]
Then $XY=\vol_n$ and $YX=-\vol_n$. Thus the two single integrals
vanish, the joint integral is the pure gauge partition $Z_g$,
and the order-reversed joint integral is $-Z_g$. These individual
letters give an algebraic check of the source rule. Section
\ref{sec:loss} gives gauge-invariant insertions with the stronger
property that an entire blocked numerator vanishes.

\paragraph{Repeated blocking.}
Let $Y_N(X)=f_n X$, and $Y_{r-1}(X)=\cB_r Y_r(X)$ with the
same kernels and scales for every coefficient. For coarse sides
$c_{r-1}$, iteration gives
\begin{equation}
 J_{c_m}(Y_m(X))=
 \left(\prod_{r=m+1}^{N}s_r^{\,2d(c_{r-1})}\right)\mathcal L(X).
 \label{eq:stop}
\end{equation}
For $Z\ne0$ the ratio to $J_{c_m}(Y_m(1))$ is exactly
$\mathcal L(X)/Z$. In particular the reflection inequality persists
for the transported \emph{joint} numerator $Y_m(\Theta X\, X)$.
This does not require the separate coarse factors to obey a new
reflection inequality. When supports merge, the original product
and all of its coincident terms remain inside $Y_m$.

\section{A mixed coefficient that cannot be recovered from the two
separate numerators}\label{sec:loss}

The preceding example has zero integrated one-point functions.
This alone would leave open recovery of a two-point function from
the two separate densities before integration. We now rule out
that recovery in general.

\begin{prop}[Loss at fixed links]\label{p:loss}
If the number of column variables strictly decreases, the
unscaled fermion block at fixed $Q$ kills an odd polynomial $x$
for which there is an odd $y$ with $\Ber_c(\cB_{\rm ferm}(xy))\ne0$.
\end{prop}
\begin{proof}
With $a$ fine and $b<a$ coarse columns, the odd part of the fine
algebra has dimension $4^a/2>4^b$. Some nonzero odd $x$ is
therefore killed. The top pairing is perfect, since each basis
monomial pairs with its complementary monomial up to sign.
Only the odd part of a partner can contribute to the even top
of $xy$. The calculation of Theorem~\ref{th:coeff} at fixed
links and $s=1$ gives the assertion.
\end{proof}

To make a test of the gauge theory, we must choose the missing
directions consistently as the links vary. Let $N$ and $M$ in the
next theorem count fine and coarse sites. Use one fixed spin and
flavor and let $Q$ on that copy be a $3M$ by $3N$ site and color
matrix. Under a gauge transformation $g$ assume
\[
           Q(U^g)=g_{\rm coarse} Q(U)g_{\rm fine}^{-1}.
\]
The coarse action is unitary. This includes the signed path average
with a fixed set of roots in Ref.~\cite{informal}.

\begin{theorem}[Gauge-invariant loss]\label{th:loss}
Let $N>M$ on the periodic Wilson lattice and assume $Q$ is
continuous and acts independently on the chosen spin and flavor.
For the positive Wilson plaquette density there exist bounded,
continuous, gauge-invariant odd insertions $A,B$ satisfying
\begin{equation}
        \cB(f_n B)=0,\qquad
        J_n(f_n AB)>0,\qquad
        J_c(\cB(f_n AB))>0 .
 \label{eq:loss}
\end{equation}
Thus no function of the two separate blocked numerators and the
blocked vacuum density alone can recover all joint integrals.
\end{theorem}
\begin{proof}
Write $D=Q^\dagger Q$ and take $r$ to be the maximum rank of
$Q(U)$. Let $e_j(D)$ be the elementary symmetric polynomials of
its eigenvalues, with $e_0=1$, and form
\begin{equation}
         P(U)=\sum_{j=0}^r(-1)^j e_{r-j}(D)D^j .
 \label{eq:projector}
\end{equation}
At rank $r$ this is $e_r(D)$ times the orthogonal projection
onto $\Ker Q$. Below rank $r$ it is zero. Indeed the scalar
polynomial is $\prod_{i=1}^r(\lambda_i-z)$ with the nonzero
eigenvalues padded by zeros. In particular $P$ is continuous,
covariant and satisfies $QP=0$ everywhere.

We need three independent columns in this kernel, transforming
as a color triplet at one site $x$. First suppose $N>3M$, as
in blocking a four-dimensional lattice by an integer factor at
least two in every direction. At a maximal-rank configuration,
write $\Pi$ for the kernel projection. The average trace of
the three-by-three site blocks of $1-\Pi$ is $r/N\le3M/N<1$.
At some site $x$ the positive block has norm less than one.
For the embedding $E_x$ of its three colors, $E_x^\dagger\Pi E_x$
is positive definite. Then $K=P E_x$ has rank three there and
transforms by $K(U^g)=g_{\rm fine}K(U)g_x^{-1}$.

For completeness the same conclusion holds for any $N>M$.
Fix a site $x$ and a spanning tree. The lattice has at least
two edges outside the tree. Choose two corresponding based loops
with holonomies $H_1,H_2$. On a dense open set the nine matrices
$H_1^iH_2^j$, $0\le i,j\le2$, span all three-by-three complex
matrices. To verify this, take the tree links to be identity,
$H_1$ diagonal with distinct eigenvalues of product one and
$H_2$ a cyclic permutation. The three shifted diagonals give three
Vandermonde matrices. The determinant of the nine vectorized
matrices is a real analytic complex-valued function on the
connected product of link groups, nonzero at this example.
Hence its nonzero set meets the open maximal-rank set.
At a point in the intersection the kernel has dimension at least
$3(N-M)\ge3$. At each site $y$ use the tree transporter from $x$
to $y$ times a linear combination of those nine words. We can
choose fixed complex coefficients giving any prescribed
three-by-three block there. Stacking the resulting blocks gives
a continuous $L(U)$ transforming as $g_{\rm fine}L(U)g_x^{-1}$.
Choose its value at the selected point to be three independent
kernel vectors. Then $K=PL$ has the required transformation and
rank. This argument uses no choice of eigenvectors as functions
of $U$.

Extend $K$ by zero in the other spin and flavor slots. Write
$k_1,k_2,k_3$ for its columns, and $\iota_k$ for the
antiderivation taking $\psi_i$ to $k_i$ and all bars to zero.
Here $k_i$ in the definition of $\iota_k$ means the $i$th
component of the vector $k$. Set
\begin{equation}
       A=\prod_{j=1}^3(K^\dagger\psi)_j,\qquad
       B=\iota_{k_3}\iota_{k_2}\iota_{k_1}\vol_n .
 \label{eq:ab}
\end{equation}
Both are odd. The three entries in $A$ transform by $g_x$.
In $B$ the change on the contracted columns gives
$\det(g_x^{-1})$. Both determinants are one, and the paired top
is gauge invariant. Exterior contraction gives
\begin{equation}
                     AB=\det(K^\dagger K)\vol_n .
 \label{eq:abdet}
\end{equation}
For example, move each linear form through the contractions using
$\iota_k(\ell C)=\ell(k)C-\ell\,\iota_k C$.
The surviving permutations give the determinant with the sign in
\eqref{eq:abdet}. Its coefficient is nonnegative and strictly
positive on a nonempty open set. Probability Haar has full support,
so $J_n(f_n AB)>0$ for the Wilson weight.

Every bar already occurs in $B$. Therefore all positive fermion
degrees of $f_n$ vanish on multiplication by $B$. Also every
component of $Q\psi$ kills $B$, by the same contraction identity
and $QK=0$. In the product with the blocking kernel no remaining
term can supply the three missing fine columns. The fine top is
zero pointwise and so is the entire blocked numerator of $B$.
Equation \eqref{eq:identity} gives the final inequality in
\eqref{eq:loss}. Replacing $B$ by zero leaves both separate
numerators unchanged while changing the joint integral. This
proves the last assertion.
\end{proof}

The insertions in this proof can extend across the lattice. They
test exact transport of arbitrary sources. They give no estimate on
the size of an error for a prescribed pair of local baryons.

\paragraph{A small exact example.}
Take two fine color triplets, one coarse triplet and
$Q=[a\Id\ \ b\Id]$ with real $a,b$. Use
$K=[b\Id\ \ {-a}\Id]^{\mathsf T}$ in \eqref{eq:ab}. Then
$\det(K^\dagger K)=(a^2+b^2)^3$. At $a=1,b=2$ the mixed
coefficient in \eqref{eq:joint} is $-125$ with unit scalar density.
After rescaling by $s=2$ it is $-125\cdot2^6=-8000$.
In both descriptions the separate blocked numerator of $B$
vanishes. The file \code{blocked.py} expands the full exterior
algebra for this example and checks the signs before and after the
integration.
\section{A positive normalization for all real diagonals}\label{sec:lower}

The reflection inequality alone gives a weak sign for the partition
function. A zero denominator would still prevent us from using
the normalized identities. Here we retain the quark motion along
every line in one direction. This gives a positive lower bound
even at $m_f=-4$, where the diagonal term vanishes.

In this section $w$ is as in Theorem~\ref{th:rp}, of positive
type, and $b_0=\int w(U)\dd U>0$. Let $Z_g$ be the corresponding
pure gauge integral. Choose a direction $t$ and define
\begin{equation}
 x_f=d_f^n,\qquad y_f=h_{ft}^n,\qquad
 W(P)=\prod_{f=1}^{N_f}|\det(x_f\Id+y_fP)|^4,\qquad
 a_0=\int_{\G} W(P)\dd P .
 \label{eq:line}
\end{equation}

\begin{theorem}[Line bound]\label{th:bound}
For even $n\ge4$,
\begin{equation}
 Z\ \ge\ Z_g\,a_0^{\,n^3}\
 \ge\ Z_g\prod_f(x_f^3+y_f^3)^{4n^3},
 \qquad Z_g\ge b_0^{\,6n^4}.
 \label{eq:bound}
\end{equation}
For Wilson hopping $h_{fa}=1$ this gives $Z>0$ for arbitrary real
diagonals. The first inequality is attained for $w=1$ and all
hopping transverse to $t$ turned off.
\end{theorem}

For comparison, the checkerboard estimate in
\qsrc{Massive/Finite/Strict}{\code{Checker.lower}} gives the
factor $\prod_f |d_f|^{12 n^4}$ for the Wilson case. The transfer
compression in Ref.~\cite{earlier}, Appendix A, gives $Z\ge Z_g$.
The line bound includes both estimates and can be strictly
stronger than either.

\subsection{Deleting hopping in one direction}

Fix a coordinate direction, and a set of flavors. For a set $D$
of layers of bonds normal to this direction, let $Z_D$ denote
the same integral with the chosen hops deleted in both senses
on those layers. The diagonal terms are unchanged. We claim
\begin{equation}
                         |Z_D|\le Z_\varnothing .
 \label{eq:deletion}
\end{equation}
Here the other directional coefficients are still spatially
constant, but may be zero.

For $D\ne\varnothing$ cut at a member of $D$ and its opposite
plane. Bring the seam to the far plane as before. In
\eqref{eq:gram} the two half amplitudes may differ because their
interior deletions differ. A deleted boundary hop removes all
index sets using that hop. It is an orthogonal coordinate
projection in the sum of positive forms. Apply Cauchy--Schwarz
and drop these restrictions in both squared norms. The result is
\begin{equation}
 |Z_D|^2\le Z_{D_+}Z_{D_-},\qquad
 |D_+|+|D_-|=2|D\setminus\{\text{two cut layers}\}|<2|D|.
 \label{eq:splice}
\end{equation}
Here $D_\pm$ duplicates the interior pattern of one half by
reflection, restoring both boundary layers. Indeed each squared
norm has the unrestricted crossing expansion and two reflected
copies of that half. This explains why one may erase restrictions
on the boundary even when only one cut belongs to $D$.

Maximize $|Z_D|$, choosing a maximizer of least cardinality.
If the maximum is positive and $D$ is nonempty, both reflected
copies must also attain the maximum by \eqref{eq:splice}.
One has fewer deleted layers, a contradiction. The zero maximum
case is immediate. The unmodified integral is nonnegative by
Theorem~\ref{th:rp}, proving \eqref{eq:deletion}. Applying this
successively to the three transverse directions with all flavors
leaves precisely the fermion lines in direction $t$.

For pure gauge fields the same reasoning replaces crossing
plaquette kernels by their constant part $b_0$. On one bond
the constant functions are an eigenspace with eigenvalue $b_0$.
Retaining just this space is a contraction in the positive form.
Project first all crossing plaquettes in one direction, and then
those still unchanged in each successive direction. After each
round the weights depend only on plaquette orientation. The final
integrand is $b_0^{6n^4}$, proving the last bound in
\eqref{eq:bound}.

\subsection{What is left on a line}

Let $\Omega_{\mathbf x}$ be the product of the $n$ gauge links
around the $t$ circle at spatial site $\mathbf x$, with the
fermion seam kept separate. The forward covariant shift on this
line satisfies the characteristic identity
\[
        \det(d\Id-h T_t)=\det(d^n\Id+h^n\Omega_{\mathbf x}).
\]
To see this, set all but the final link to identity by successive
basis changes and diagonalize the remaining unitary matrix.
For an eigenvalue $z$ the cyclic shift has characteristic
polynomial $\lambda^n+z$, due to the seam. The formula extends
to $h=0$ by continuity. In each flavor two spin components
propagate forward and two backward, so the determinant is the
fourth power of the modulus in \eqref{eq:line}. The reduced
integral is
\begin{equation}
     \int\prod_p w(U_p)\prod_{\mathbf x} W(\Omega_{\mathbf x})\dd U .
 \label{eq:lines}
\end{equation}
Since $n$ is even, $x_f,y_f\ge0$. For $P\in\G$,
\[
 \det(x\Id+yP)=x^3+y^3+x^2y\,\chi_{\bf 3}(P)
                         +xy^2\,\chi_{\overline{\bf 3}}(P).
\]
Products of characters decompose with nonnegative integral
multiplicities \cite{fh}. Hence $W$ has nonnegative character
coefficients and $a_0\ge\prod_f(x_f^3+y_f^3)^4$.

\begin{lemma}\label{l:loop}
For any assignment of finite-dimensional unitary representations
$\rho_{\mathbf x}$ to the spatial sites,
\[
      \int\prod_p w(U_p)
              \prod_{\mathbf x}\chi_{\rho_{\mathbf x}}
                         (\Omega_{\mathbf x})\dd U\ \ge\ 0 .
\]
\end{lemma}
\begin{proof}
Use the space of square integrable functions of a spatial layer
$V$ with values in $\bigotimes_{\mathbf x}\rho_{\mathbf x}$.
Let $C$ be the product convolution with link kernels
$w(W_e V_e^\dagger)$, acting trivially on the tensor indices.
It is positive and trace class. For example, each one-link
operator has a continuous positive kernel on a compact group and
finite diagonal integral $w(1)$. Equivalently, the finite
character partial sums of its nonnegative eigenvalues counted
with multiplicity are bounded by $w(1)$, by subtracting the
corresponding positive spectral kernels and evaluating the
continuous positive remainder on the diagonal.

Let $A$ multiply by the spatial plaquette weight, a bounded
self-adjoint operator even for real signed $w$. Average over
spatial gauge transformations $g$ to obtain the orthogonal
projection
\[
        (\Pi u)(W)=\int \rho(g)u(W^{g^{-1}})\dd g,\qquad
        \rho(g)=\bigotimes_{\mathbf x}\rho_{\mathbf x}(g_{\mathbf x}),
 \qquad W^g_{xy}=g_xW_{xy}g_y^{-1}.
\]
It commutes with $C$ and $A$ by invariance. Put $B=C\Pi\ge0$.
Changing variables in this average gives the transfer kernel
from a layer $V$ to $W$, with temporal links $g$,
\[
         \int \rho(g)\prod_e w((W^g)_e V_e^\dagger)\dd g .
\]
The product of these kernels around the periodic direction and
trace over the tensor indices give exactly the inserted characters
in the lemma. Thus the integral equals
$\Tr[(B^{1/2} A B^{1/2})^n]$. One may first truncate the positive
spectral expansion of $C$ by representations, and pass in trace
norm. The equality also follows by cycling the trace of the
integral operators. The operator inside the power is self-adjoint
and $n$ is even, proving the sign.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{th:bound}]
In \eqref{eq:lines} retain the trivial character at every spatial
site. Every omitted integral is nonnegative by Lemma~\ref{l:loop}.
This gives $Z_g a_0^{n^3}$. For $w=1$ the holonomies on the
different lines are independent Haar matrices, so if transverse
hopping is absent this term is the full answer.
\end{proof}

For $x_f=y_f=1$ the constant coefficient for one flavor is $92$,
where keeping only the explicit constant in the determinant
gives $16$. For six flavors the full coefficient is
$429\,600\,060\,173\,571\,952$. The test \code{characters.py}
computes it both by tensor products and by the Weyl integral
formula on the two-dimensional torus. This improvement is at
the original cutoff. After extracting scale-dependent factors
one would need bounds relative to those factors, in the coarse
volume. Equation \eqref{eq:bound} alone gives no such estimate.

\subsection{The cell inequality}

For clarity we record the consequence for Eq.~(103.6) of
Ref.~\cite{informal}. Let a rectangular tiling have an even
number of cells in every direction, $m$ cells in total. Each
insertion is homogeneous in fermion parity and internal to the
design cell. Write $X^{[i]}$ for its reflected copy at cell $i$,
using antiperiodic continuation. With $\omega=\mathcal L/Z$,
\begin{equation}
 \left|\omega\left(\prod_i X_i^{[i]}\right)\right|
 \le\prod_i z(X_i),\qquad
 z(X)=\left|\omega\left(\prod_i X^{[i]}\right)\right|^{1/m}.
 \label{eq:chess}
\end{equation}
Here all products use one fixed order. To see the possible
signs, composing two different generating reflections on a
letter in the two orders gives opposite signs by the Clifford
relations in \eqref{eq:theta}. On links the corresponding
reflections commute. A full normal winding also gives a minus
sign on each fermion. Within one direction adjacent reflections
generate translations and each reflection squares to one.
Thus different paths to the same cell in the alternating
orientation convention agree up to a single parity sign.
Reordering homogeneous cell factors changes at most another sign.
All disappear after taking absolute values.

For the standard reflection argument \cite{biskup}, divide each
of the finitely many candidate cell insertions by $z(X)+\epsilon$
and maximize the absolute value over assignments of these
candidates to the cells. At a positive maximum, cutting on two
opposite cell boundaries and applying the Cauchy--Schwarz
inequality for \eqref{eq:gram} forces both duplicated halves to
attain the maximum. In one direction choose a maximizing array
having a longest possible run of identical slices, comparing
the design labels. If the run is shorter than half the period,
copy the half ending with that run to double it. Otherwise
copy a half inside the run to fill the period. Thus all slices
can be made equal. The argument in each later direction preserves
all earlier equalities. A homogeneous array has absolute value
at most one by the definition of $z$. Let $\epsilon\downarrow0$
to obtain \eqref{eq:chess}. The proof does not require the side
counts to be powers of two.
\section{A converse using gauge-invariant tests}\label{sec:converse}

Can an incorrect seam sign or a negative character coefficient
escape detection because only gauge-invariant tests are allowed?
It is easy to test a convolution with an individual matrix entry
if its endpoints may transform freely \cite{creutz}. Such an entry
is not itself an admissible observable in Theorem~\ref{th:rp}.
Here the restriction can be handled explicitly.

Fix the two cuts and the adjoint \eqref{eq:theta}. For this section
allow each plane and flavor its own real scalar $c$ multiplying
both of its crossing terms in the table, relative to the displayed
signs. Keep the two interiors reflected copies with real parameters.
Take $w$ real, continuous, central, invariant under inversion,
nonzero Haar almost everywhere and $b_0>0$. For an irreducible
representation $\lambda$ put
\[
 b_\lambda=\frac{1}{\dim\lambda}
          \int_{\G} w(V)\overline{\chi_\lambda(V)}\dd V .
\]
This is the eigenvalue of one-link convolution on the
$\lambda$ matrix coefficients. In particular
$b_{\bar\lambda}=b_\lambda$.

\begin{theorem}\label{th:converse}
Reflection positivity for all internal gauge-invariant insertions
of either parity holds if and only if all $c$ and all $b_\lambda$
are nonnegative. One odd test with three colors detects each
wrong crossing sign. A gauge network on seven tangential edges
detects each negative nontrivial $b_\lambda$.
\end{theorem}
\begin{proof}
Sufficiency follows by Peter--Weyl decomposition and
\eqref{eq:gram}. For necessity we use the expansion in
\eqref{eq:gram} as an identity, without assuming any signs.

Write $F_+=p_+ \exp(H_+)$ with $p_+$ the product of the
interior gauge weights. To realize a desired polynomial $Y$ on
the half, take
\[
       X_\epsilon=\frac{p_+}{p_+^2+\epsilon}\,
                          \exp(-H_+)Y .
\]
These insertions are bounded for each $\epsilon>0$ and invariant
if $Y$ is invariant. The product $F_+X_\epsilon$ tends to $Y$
almost everywhere with a scalar multiplier bounded by one.
Each internal plaquette product has Haar distribution under
the product link measure. There are finitely many of them, so
$p_+\ne0$ almost everywhere. Dominated convergence applies to
each half coefficient and the bounded crossing kernel. Thus
the inequality applies to the limiting half amplitudes obtained
by using $Y$ in place of $F_+X$.

To test a single $c$, choose the three colors of one crossing
letter at one site and spin in that flavor and plane. Let $Y$
be the positive top with precisely those three letters missing,
ordered with a sign so that the complementary product gives the
top. This is invariant because a full color triple transforms by
a determinant one. Only the matching subset $I$ occurs in
\eqref{eq:gram}. Its amplitude is constant of modulus one. Hence
\[
                        c^3 b_0^E\ge0 ,
\]
which fixes the sign including at the far plane.

For the gauge test take $Y$ equal to the full positive top
times a gauge-invariant function of just one boundary layer.
Only $I=\varnothing$ contributes. Choose neighboring vertices
$u,v=u+e_1$ within that layer and join them by three paths.
Use the direct bond and the two detours with steps
$(e_2,e_1,-e_2)$ and $(e_3,e_1,-e_3)$. The paths are edge
disjoint and use seven edges in total. Write $V_j$ for their
ordered transports from $u$ to $v$.

Every irreducible $R$ of $\G$ has a nonzero invariant tensor in
$R^{\otimes3}$ \cite{anisimov}. For a short proof, write the
highest weight as $(p,q)$ and take the highest weight summand
in $\Sym^p\CC^3\otimes\Sym^q(\CC^3)^*$. It contains
$e_j^{\,p}\otimes(e^{j+1})^q$ for $j=1,2,3$ with cyclic indices.
Indeed these are conjugates of the tensor of a highest vector
and a highest covector, using a basis order in which the two
indices are first and last. Contract the three copies with
$p$ column determinants and $q$ covector determinants. The
resulting invariant trilinear form is nonzero on this triple.
Unitarity gives an invariant vector $a$ of norm one.
The function
\[
   \Phi(V)=\left\langle a,\,
          [R(V_1)\otimes R(V_2)\otimes R(V_3)]a\right\rangle
\]
is gauge invariant and $\Phi(1)=1$. Each edge occurs exactly
once in $R$ or its dual. Its contribution to \eqref{eq:gram}
is therefore
\[
                b_\lambda^7 b_0^{E-7}\|\Phi\|_2^2\ge0 .
\]
This fixes the sign of every nontrivial coefficient.
\end{proof}

\paragraph{In what sense are seven edges needed?}
Here length counts nontrivially labeled edges in a boundary
Fourier component, after forming the half amplitudes. It does
not measure the support of $X_\epsilon$ in the bulk. In the
absence of fermion labels an invariant nontrivial component
cannot have a vertex of degree one, by averaging over the gauge
group at that vertex. The boundary graph is simple and bipartite.
If its two active parts have sizes $l_1,l_2$ and there are $k$
edges, then $2l_1,2l_2\le k\le l_1l_2$. For positive odd $k$
this forces $k\ge7$.

To see sharpness even at fixed finite fermion content, choose
$\lambda$ outside every representation and dual occurring in
the finite exterior space of all crossing letters at one vertex.
Use
\[
       w=1-\epsilon(\chi_\lambda+\overline{\chi_\lambda}),
       \qquad 0<2\epsilon\dim\lambda<1 ,
\]
with positive hopping coefficients. Only $\lambda$ and its dual
have nonzero nontrivial multipliers, both negative. The family of
half amplitudes transforms on the boundary subset indices by the
exterior action on the crossing letters or its dual. This follows
by changing the interior link and spin variables at the boundary
vertices in the definition of $b_I$. At a leaf the sole nontrivial
edge would have to pair with its dual in that exterior space,
which is impossible by the choice of $\lambda$. The scalar
coefficients $c_I$ are constant on the color multiplets. Thus
every nonzero component with fewer than seven active edges has
a nonnegative eigenvalue. The seven-edge test is sharp for this
family of weights.

\section{Checks and scope}\label{sec:scope}

\paragraph{Independent calculations.}
The check \code{reflection.py} takes four time sites, two spin
slots with opposite projector signs and a skew mixing within
each slice. It computes the full paired integral by a Pfaffian
recursion and the two halves by a separate subset expansion.
For six parameter choices it compares all $256^2$ pairs of
half monomials, including odd ones. It also tests the effect of
a wrong reversal and a changed seam. These $393\,216$ equalities
test the sign convention in a small model. The proof of
Theorem~\ref{th:rp} treats all links, colors and flavors.
The other programs check the mixed coefficient of
Sec.~\ref{sec:loss}, the line coefficient of
Sec.~\ref{sec:lower} and the seven-edge graph. A separate
program, \code{colored\_links.py}, uses rational noncommuting
rotation matrices in $\G$. It verifies 90 forward and backward
line determinant comparisons with different seam positions,
the covariance of the triplet kernel and its behavior at rank loss.

\paragraph{Formal statements.}
The following are in the \code{BoundaryCheck} namespace.
\begin{itemize}
\item \code{crossing\_squares} proves the subset identity with
the order-reversing operation of the actual Grassmann algebra.
\code{reflected\_at\_stop} uses the archived bare reflection
theorem to transport the reflected measurement.
\item \code{External.integrated} proves the rescaled top
identity for a fixed fermion matrix $Q$ with arbitrary finite
external Grassmann pairs in the same exterior algebra.
\code{External.ordered\_step} computes the signed two-source
expansion. The proof uses the archive's single-kernel Berezin
identity \qsrc{QCD/Step/Wrapper}{\code{Kit.insulate}}.
\item \code{coefficients}, \code{single\_odd}, \code{joint\_odd}
and \code{odd\_pair\_test} use the original regulator and its
blocking sequence. \code{joint\_survives} proves the fixed-link
loss in Proposition~\ref{p:loss} for every matrix under strict
reduction.
\item Given the splice inequality, \code{maximum\_at\_empty}
proves the extremum argument. The edge count and sign tests
use \code{minimum\_odd} and the two odd powers.
\end{itemize}
The independent gauge integral proof, the construction of
gauge-invariant sources in Theorem~\ref{th:loss}, the line
bound and the representation arguments are written proofs.
The Lean replay includes the existing bare theorem as an input
to its consequences. It does not constitute a second machine
derivation of that theorem.

The recorded Lean 4.32.0 kernel replay covers six local modules.
Nanoda checked 53,327 declarations including dependencies
for 30 roots, allowing \code{propext}, \code{Classical.choice}
and \code{Quot.sound}. The checks here require no assumption of
a continuum QCD limit.

\paragraph{Conclusion.}
With the two antiperiodic cuts treated together, arbitrary real
diagonals respect the reflection inequality on internal
gauge-invariant words of both parities. The same marked density
must be transported through every block. The counterexample in
Sec.~\ref{sec:loss} shows that recovering mixed coefficients
from separate blocked numerators can be impossible. Controlling
these joint insertions in multiscale estimates after their
supports meet remains a separate problem.

\paragraph{Verification files.}
L.~Buttigan, \emph{Reflection positivity and joint insertions for
Wilson fermions with unequal masses} (verification code, version
1.0.0), Zenodo,
\href{https://doi.org/10.5281/zenodo.25434170}{doi:10.5281/zenodo.25434170}.
The metadata are public and the files are restricted. The author
can supply the MIT-licensed ZIP directly. It includes the Lean
sources, Python checks, hashes and replay transcripts. The archived
proof tree is obtained separately.

\paragraph{Use of AI.}
OpenAI Codex (GPT-6) assisted with mathematical reasoning, literature
search, implementation, proofs and drafting. Most of the text was
generated with this assistance.

\licensecredit
\end{document}